\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Undecidable Growth of Generation Length}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Undecidable Growth of Generation Length in Nonassociative Algebras},
  pdfsubject={Decision problems for finite lists of multilinear identities},
  pdfkeywords={Algebra length, multilinear identities, growth, automatic graphs, computability}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\DeclareMathOperator{\rank}{rank}

\newcommand{\RR}{\mathcal R}
\newcommand{\CC}{\mathcal C}

\newcommand{\NN}{\mathbb N}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\nolinkurl{#1}}}}
\begin{document}
\title{\textbf{Undecidable Growth of Generation Length\\ in Nonassociative Algebras}}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
The length of a generating subspace is the least leaf bound on
words needed to span an algebra. Given finitely many multilinear
identities, let \(\lambda(N)\) be the largest such length among all
models of dimension at most \(N\).
Over any fixed field, no algorithm distinguishes linear from exponential
growth of \(\lambda\), even under a promise that one of these alternatives
holds. One bilinear product and one generator suffice. We first encode
halting by allowing or forbidding repeated branching in a product tree.
A quantitative construction then relates \(\log\lambda\) to the longest
walks in graphs recognized by a finite automaton. Over each finite or
algebraically closed field, polynomial boundedness and the condition
\(\log\lambda(N)=\Theta(N^\alpha)\) for fixed rational \(0<\alpha<1\)
are \(\Sigma^0_2\)-complete. Convergence of the normalized double logarithm
is \(\Pi^0_3\)-complete. All reductions use only monomial zeros and
equalities between multilinear monomials.
\end{abstract}


\section{What can be decided from the identities?}\label{sec:intro}

On a basis \(e_1,\ldots,e_N\), consider the two multiplication tables
\[
 e_i e_1=e_{i+1}\quad(1\le i<N),\qquad
 \text{or}\qquad e_i e_i=e_{i+1}\quad(1\le i<N),
\]
with all other products zero in each table. Starting from \(e_1\), the
shortest word reaching \(e_N\) has respectively \(N\) and \(2^{N-1}\)
leaves. The last multiplication forces the claimed lengths by induction.
The problem here is to tell, from identities alone, which growth is
possible when the multiplication table itself may vary.

Fix a field \(K\). An algebra is a vector space with a finite nonempty
list of named bilinear products. We assume no unit, associativity or
constants. An input \(\RR\) specifies these names and finitely many laws
\(u=0\) or \(u=v\). Each nonzero side is a planar binary word with
products at its vertices, using each of the same \(d\ge2\) variables
once. Each leaf has cost one, irrespective of the product at its parent.
The orders of the variables may differ. The laws hold for all
substitutions, including repeated arguments.

For a generating subspace \(S\) of a nonzero finite-dimensional algebra
\(A\), write \(W_i\) for the span of words of at most \(i\) leaves in
\(S\), with \(W_0=0\). Put \(L(A,S)=\min\{i:W_i=A\}\). Over all such
pairs satisfying \(\RR\), define the following maxima for integer
parameters \(N\ge1,\ 1\le k\le N\) and \(B\ge0\):
\begin{align*}
 \Lambda_\RR(N,k)&=\max\{L(A,S):\dim A\le N,\ \dim S=k\},\\
 \Lambda_\RR(N)&=\max_{1\le k\le N}\Lambda_\RR(N,k),\\
 M_\RR(B)&=\max\{L(A,S):\dim A-\dim S\le B\}.
\end{align*}
Thus \(k\) is the dimension of the chosen generating subspace, which
need not be minimal. We call \(\dim A-\dim S\) the excess. All logarithms have
base two. Throughout, \(\lambda(N)\) denotes either dimension profile,
with \(k\) fixed for the restricted profile. Write
\begin{equation}\label{eq:xy}
 Y(N)=\log\max\{2,\lambda(N)\},\qquad X(N)=\frac{\log Y(N)}{\log N}
\end{equation}
for \(N\ge2\) in the unrestricted case and \(N\ge\max\{2,k\}\) otherwise.
For instance, \(Y(N)=\Theta(N^\alpha)\)
implies \(X(N)\to\alpha\). The converse fails even among the lists constructed here.

\begin{theorem}[Linear versus exponential]\label{th:promise}
Over every fixed field, for one product, there is no algorithm
distinguishing
\[
 \lambda(N)=\Theta(N)\qquad\text{from}\qquad
 \log\lambda(N)=\Theta(N),
\]
even if termination and correctness are required only on inputs
satisfying one of the two displayed alternatives. The conclusion holds for the unrestricted
profile and for every fixed \(k\ge1\). With the number of products part
of the input, laws of degree at most three suffice.
\end{theorem}

The constants in these orders can depend on the input. The exponential
alternative requires a positive lower rate at all sufficiently large
dimensions, without prescribing that rate. For finite or algebraically
closed fields each \emph{individual} \(\lambda(N)\) is computable
(Lemma~\ref{lem:finite}). The theorem rules out a uniform procedure
for using the identities, even with such finite computations, to
determine the asymptotic alternative.

A second question is how
many quantifiers over integers are needed to recognize finer growth
properties. A set is \(\Sigma^0_2\) if membership has the form
\(\exists u\,\forall v\,D(e,u,v)\) with \(D\) computable. For
\(\Pi^0_3\) the form is \(\forall j\,\exists u\,\forall v\,D(e,j,u,v)\).
Completeness means membership and hardness under computable many-one
reductions, using any effective coding of finite inputs. Here an index
set consists of the codes of all lists having the stated property.
We take \(\NN=\{0,1,\ldots\}\).

\begin{theorem}[Index sets]\label{th:index}
For every fixed finite or algebraically closed field, the following
sets of lists are complete as indicated, with either choice of profile.
\begin{center}
\begin{tabular}{@{}lc@{}}
\toprule
Property & Class\\
\midrule
\(\lambda(N)\) is polynomially bounded & \(\Sigma^0_2\)\\
\(Y(N)=\Theta(N^\alpha)\), for a prescribed rational \(0<\alpha<1\)
 & \(\Sigma^0_2\)\\
\(Y(N)=\Theta(N^\alpha)\) for some real \(0<\alpha<1\)
 & \(\Sigma^0_2\)\\
\(X(N)\) converges & \(\Pi^0_3\)\\
\bottomrule
\end{tabular}
\end{center}
The classifications hold in each of two input families: one product
with unrestricted law degrees, and any finite number of products with
law degrees at most four. In both families the hardness results hold
over every fixed field. Hardness in the first row persists on lists
with \(X(N)\to0\). For every fixed rational \(0<\alpha<1\), the
reductions in both middle rows output only lists with \(X(N)\to\alpha\).
\end{theorem}

\subsection{Relation to earlier work}

Guterman and Kudryavtsev obtained general length bounds and studied
classes of slowly growing length \cite{GK20,GK22}. For example,
their analysis of Jordan algebras \cite{GK25} distinguishes a linear
bound for commutative Jordan algebras in characteristic different
from two from the behavior allowed by the Jordan identity alone.
Such results analyze specific hypotheses. Theorem~\ref{th:promise}
asks for one decision procedure taking the hypotheses as input.
The length profiles and their growth laws are studied in \cite{Li1,Li2}.
The lower bound of \cite{Li5} applies once a profile is unbounded.
Both alternatives here already have that property.

For finitely presented graded algebras there are undecidability
results about Hilbert series \cite{Anick,Pion}. In particular,
Piontkovskii \cite{Pion} treats the problem of equality of a radius
of convergence to a prescribed rational number in characteristic zero.
Two changes matter here. Relations on selected generators are replaced
by identities valid on \emph{every} substitution. Moreover, \(N\)
bounds the dimension of a whole algebra, and the extremum ranges over
all such models. To get an upper bound one must control even models
unrelated to the one used for the lower bound.

The graph constructions use synchronous automata as in automatic
structures \cite{KNRS}. Kari's nilpotency theorem for one-dimensional
cellular automata \cite{Kari} concerns a related question of eventual
extinction. We give the machine
reductions explicitly, since every word of every width is a possible
starting point here. Non-overlapping codes \cite{Blackburn} help
replace several operations by one. Context evaluations, familiar from
rank methods for tree series \cite{BL,KMW}, will force independent
vectors at many degrees. The quantitative step is to charge
\((h+1)^2\) dimensions per selected edge of a walk of width \(h\).
This count determines the exponent in the walk estimate up to an
additive logarithmic error.

Sections~\ref{sec:switch} and~\ref{sec:code} prove
Theorem~\ref{th:promise}. Sections~\ref{sec:walk} and~\ref{sec:clock}
give the quantitative reduction and its applications.
Section~\ref{sec:index} proves the upper bounds in the hierarchy.

\subsection{Two conventions used in the proofs}

\begin{lemma}[Graded reduction]\label{lem:graded}
The three maxima exist. In computing them one can take a positively
graded algebra \(G\) generated by \(G_1=S\), with \(L\) its last
occupied degree. At excess at most \(B\), one has \(L\le2^B\).
Every root-to-leaf path of a nonzero word on \(G_1\) contains at most
\(B\) product vertices.
\end{lemma}
\begin{proof}
Take \(G_i=W_i/W_{i-1}\) and the products induced by the filtration.
On homogeneous arguments, each side of a law is obtained by projecting
to the same total degree. Multilinearity gives the law on all arguments.
The classes of words of length \(i\) span \(G_i\), so the length and
both dimensions are unchanged. Each occupied degree beyond one is a
sum of two smaller occupied degrees, hence at most twice its immediate
predecessor in the ordered support. There are at most \(B\) degrees
beyond one, and the degrees on a path increase strictly upwards.
Zero-product algebras supply admissible pairs. Even for unbounded
\(\dim S\) at fixed excess, the possible lengths form a finite set.
\end{proof}

To specify a list, we label each product with two requested input
types and one output type. For every mismatch between a child product
and its parent, put the corresponding three-leaf monomial equal to
zero. These are ordinary identities. A leaf has no prescribed type and
can fill any request. We write a step \(a:p\to q\) for a product
\(a:(p,T)\to q\), where no product outputs \(T\). Its right argument
in a nonzero word is a leaf. Paths are written in order of application:
\(ab\) means \(b(a(x,t_1),t_2)\). In path identities the auxiliary
variables keep their chronological positions unless otherwise specified.

\section{When can a branch be repeated?}\label{sec:switch}

Let \(F\) be a partial function on words over a finite nonempty alphabet
\(\Gamma\), preserving word length. Assume its graph is synchronous:
a finite automaton accepts the pairs of letters read in parallel
exactly for the pairs \((w,F(w))\). Call \(w\) live if every iterate is
defined. At each width the graph is finite, so a live word eventually
reaches a cycle. The width is unbounded.

\begin{proposition}\label{prop:switch}
From the graph automaton one can compute a list \(\RR_F\) of laws
of degree at most three such that, over every field and for every
integer \(B\ge0\),
\[
 B+1\le\Lambda_{\RR_F}(B+1,1)\le M_{\RR_F}(B).
\]
If no word is live then \(M_{\RR_F}(B)\le2(B+1)\). If a live word
exists then \(\log\Lambda_{\RR_F}(B+1,1)=\Theta(B)\) as \(B\to\infty\).
\end{proposition}

\begin{example}[Why final words must be tested]
On binary words of positive width, let \(F\) add one, leaving the
successor undefined on the all-ones word. Leave the empty word outside
the domain. The graph is synchronous, as one sees by reading from the
least significant bit. At width \(h\) there is a run with \(2^h-1\)
edges, yet no word is live. Proposition~\ref{prop:switch} gives linear
growth. Adding a wraparound edge at every positive width changes the
answer to exponential growth. The issue is whether one complete
branch-to-branch path can be used indefinitely.
\end{example}

\subsection{The list}

Take a complete deterministic automaton \(D\) for the domain of \(F\)
by projecting the graph to its first word and determinizing. Augment a
complete deterministic graph automaton by two copies of \(D\), one per
track, retaining the graph acceptance test. Write \(P\) for the augmented
state set, \(p_0\) for its initial state, \(\pi_i(p)\) for the domain
coordinate on track \(i=1,2\) of a state \(p\). Both
coordinates of the initial state are initial in \(D\). Use disjoint types \(P,D,S,V,T\), with one type per state.
Here and below \(D\) also denotes its state set. Take one branch
\(\mu:(V,V)\to S\) and the steps
\[
 I:S\to p_0,\qquad B_{p,ab}:p\to p',\qquad
 C_i(p):p\to \pi_i(p),\qquad A_{d,a}:d\to d',\qquad E_d:d\to V.
\]
Primes denote the transitions on the displayed letters. Even transitions
to a dead state are included. In addition to mismatches impose
\(E_d=0\) for nonaccepting \(d\), and the following path equalities:
\begin{align}
 I C_1(p_0)&= I C_2(p_0),\label{eq:start}\\
 B_{p,ab} C_i(p')&= C_i(p) A_{\pi_i(p),a_i}
     &&((a_1,a_2)=(a,b)),\label{eq:slide}\\
 C_1(p) E_{\pi_1(p)}&= C_2(p) E_{\pi_2(p)}
     &&(p\text{ accepting in }P).\label{eq:end}
\end{align}
All names in this construction denote products, including the two
connectors \(C_i(p)\).

\subsection{The words represented by paths}

A complete path from \(S\) to \(V\) consists of \(I\), a paired
prefix, one connector, an ordinary suffix, and \(E\). If the prefix
has tracks \(u_1,u_2\) and the suffix reads \(z\), the path represents
\(u_i z\) for connector \(i\). It has \(h+3\) steps at width
\(h=|u_i z|\). Its final domain state tests this represented word.
For example, for an accepted pair \((ab,cd)\) the change of spelling
has the following form, suppressing state and auxiliary indices:
\[
 \begin{aligned}
 I C_1 A_a A_b E
 &\;=\;I B_{a,c} C_1 A_b E
 \;=\;I B_{a,c} B_{b,d} C_1 E\\
 &\;=\;I B_{a,c} B_{b,d} C_2 E
 \;=\;I C_2 A_c A_d E.
 \end{aligned}
\]
The middle change of connector uses the acceptance test on the
\emph{entire} pair.

Sliding the connector to the start by \eqref{eq:slide} gives an
ordinary spelling. Equation~\eqref{eq:start} chooses either track there.
For any accepted pair \((w,w')\), inverse slides can now spell the
whole pair on track one. Equation~\eqref{eq:end} changes tracks, after
which forward slides give the ordinary spelling of \(w'\).
Consequently the complete path for a word with a finite run vanishes:
follow the run to the first word outside the domain and use \(E_d=0\).
In the other direction the property of representing a live word is
invariant under each local equality, in either direction. For the end
move this uses functionality, since \(w\) is live exactly when \(F(w)\)
is live on a defined edge. In particular we do not require that a
partially paired prefix extend to an accepted pair.

\begin{proof}[Proof of Proposition~\ref{prop:switch}]
If no word is live, two successive branches along a path would enclose
a vanishing complete path. Hence no two branches are comparable. Two incomparable
branches would have a branching common ancestor since a step has
only one non-leaf input available. Thus there is at most one branch.
It consists of at most three chains of steps joined at that branch.
By Lemma~\ref{lem:graded} the number of leaves is at most \(2(B+1)\):
each of the two chains below the branch shares the upper chain in its
path budget.

For a linear lower bound follow any \(B\) successive paired transitions
starting at \(p_0\). On \(e_0,\ldots,e_B,\tau\) let just the designated
transition at position \(j\) take \((e_{j-1},\tau)\) to \(e_j\).
All other table entries vanish. Only matched paths survive and every
slide involves a connector, so all laws hold. In the subalgebra generated
by \(g=e_0+\tau\), the vectors \(g,e_1,\ldots,e_B\) form a basis in
degrees \(1,\ldots,B+1\), respectively. In particular \(g\) need not
produce its two components separately.

Suppose now that \(h\) admits a live word. Collect all complete paths of
this width representing live words. For a proper prefix \(u\) of such a
path let \(R(u)\) be the set of literal step strings completing it to a
path in the collection. Identify prefixes at the same length and type
exactly when their sets \(R(u)\) agree. There are finitely many classes,
say \(c_h\), including the empty prefix. Appending a step is well
defined on classes by taking the corresponding left quotient of \(R(u)\).

Take independent \(v_0,\tau\) of degree one and types \(V,T\), and \(n\)
levels. At level \(i\) the product \(\mu(v_{i-1},v_{i-1})\) is the empty
prefix vector. Supply one basis vector per proper prefix class. A step
with right argument \(\tau\) appends that step, returning zero when no
completion exists and \(v_i\) at completion. Unspecified entries vanish.
The table respects the types. To check an equality on basis inputs,
any nonzero side must append two steps to an available prefix, with both
auxiliaries equal to \(\tau\). The other side has precisely the same
completions, including the empty completion, by local invariance and the
matching external types. A completed path cannot admit more steps from
its terminal \(V\). No forbidden \(E_d\) occurs. This proves every law.

The grading assigns a prefix of length \(j\) degree
\(2\deg v_{i-1}+j\) and \(\deg v_i=2\deg v_{i-1}+h+3\).
The element \(v_0+\tau\) starts the first level by squaring with \(\mu\)
and serves as the auxiliary input at every step. Its subalgebra reaches
\(v_n\), with
\[
 \deg v_n=(h+4)2^n-(h+3),\qquad
 \dim\langle v_0+\tau\rangle_{\rm alg}\le 2+n(c_h+1).
\]
Taking \(n=\lfloor(B-1)/(c_h+1)\rfloor\) for large \(B\) gives
the exponential lower bound. Lemma~\ref{lem:graded} supplies the upper
bound.
\end{proof}

\subsection{From blank-tape halting to a live word}

Take a deterministic machine on a semi-infinite tape with a left-end
marker, programmed never to move past that marker. Use a word
of width \(h\ge1\) for its first \(h\) cells, a unique head carrying
the state, and an independent single timer mark. Malformed words and
the empty word have no successor. In a halting state reset to the
canonical blank configuration of this width, with head and timer at
the first cell. Otherwise perform one machine step and move the timer
one cell right, leaving the map undefined upon overflow of either
track. Give the reset priority over timer expiry. These checks are
synchronous: uniqueness of marks is regular, the local tape update
needs only a bounded window, and the reset output is a fixed pattern
at each width.

Every infinite run resets, even from an arbitrary initial configuration.
After the first reset it must run from blank and halt to reset again.
Conversely a halting blank computation fits at a sufficiently large
width and then repeats forever. Thus a live word exists exactly in the
halting case. Blank-tape halting is undecidable \cite{Soare}.
Adjoining \(k-1\) annihilating basis vectors to the algebra and to its
generators preserves every law, the excess and the length. This proves
the variable-signature assertion of Theorem~\ref{th:promise}. The next
section removes the extra products.

\section{Encoding the products by one product}\label{sec:code}

The encoding must control algebras with arbitrary substitutions into
the extra places used to distinguish the operations. Substituting the
same auxiliary vector everywhere would give too little information
over small fields.

\begin{proposition}\label{prop:code}
For a list \(\RR\) on \(m\) products there is an effective one-product
list \(\CC\). Put \(\ell=\lceil\log m\rceil\), \(H=2\ell+3\),
\(c=1+mH\) and \(C=2(2H+1)\). For \(B\ge c,\ k\ge1\),
\begin{equation}\label{eq:code}
 (H+1)\Lambda_\RR(\lfloor B/c\rfloor,1)-H
 \ \le\ \Lambda_\CC(B+k,k)\ \le\ M_\CC(B)\ \le\ C M_\RR(B).
\end{equation}
The rightmost inequality holds also for smaller \(B\).
\end{proposition}

\subsection{Recognizing a code in a tree}

Choose distinct binary strings \(v_i\) of length \(\ell\), and use
\(w_i=0^{\ell+1}1v_i1\). No nonempty proper suffix of a codeword is
a prefix of any codeword: a short suffix ends in one, and a longer
match would force another occurrence of \(0^{\ell+1}\).
For product \(i\), form \(C_i(x,y;t_1,\ldots,t_H)\) from \(xy\) by
reading \(w_i\) in order and replacing the current term \(u\) by
\(ut_j\) for zero and \(t_j u\) for one. We call the \(t_j\) pads.

Allow a leaf to carry any state. The permitted transitions are
\[
 (V,V)\longrightarrow P_\epsilon,\qquad
 (P_p,T)\longrightarrow Q(p0),\qquad
 (T,P_p)\longrightarrow Q(p1).
\]
Here \(Q(p)=P_p\) for a proper prefix, including the empty prefix
\(\epsilon\), and \(Q(w_i)=V\). Undefined transitions are omitted.
A tree admitting such a labeling is legal.

\begin{lemma}\label{lem:sync}
In every legal labeling of a substituted \(C_i\), the initial pair
uses \((V,V)\), the pads are leaves of type \(T\), and the output is
\(V\). Legality is enforced by finitely many monomial zeros.
\end{lemma}
\begin{proof}
On the trunk above \(xy\) the carried state cannot be \(T\), so every
pad transition must agree with its specified orientation. If the first
pair transition above \(xy\) occurs at step \(j>1\), the preceding
\(j-1\) bits complete a codeword. This contradicts non-overlap. If it
occurs at step one, the remaining \(H-1\) bits must form a code prefix,
also impossible. Thus the full \(H\) steps consume pads, forcing the
state of \(xy\) to be \(P_\epsilon\), produced only by a pair.

Set \(D=2H+2\), with height counted in edges. A legal tree of height
at least \(D\) has a unique root state determined by its truncation
at depth \(D\). Indeed, read upwards on a longest path from the internal
vertex at depth \(D-1\). Within the first \(H+1\) edges a pair must
occur, followed by \(H\) pad transitions. This identifies a \(C_i\)
pattern in the truncation. By the first assertion every labeling makes
this same pattern end in \(V\), and the rest of the ascent is forced. From \(V\) only a pair
is possible. From a prefix state the side occupied by the path
determines the next bit and thus the next state.

Forbid every illegal tree of height at most \(D+1\) by setting its
monomial with distinct variables equal to zero. Pruning preserves
legality. Conversely, if none of these patterns occurs under substitution,
label the top truncation of height \(D+1\) and use induction on the
children. A child of height at least \(D\) has the same root state as
its truncation, while shorter children are fully visible. Thus the
labelings fit together.
\end{proof}

\begin{remark}[Small forbidden patterns]\label{rem:small}
There is a shorter enumeration. Start with \(Y=(xy)\) or
\(Z=((xy)(uv))\) and attach at most \(D\) parents, each adding one
leaf on either side. For every resulting \(R\), test \(R,(RY),(YR)\)
with fresh variables, forbidding just the illegal forms. This gives
at most \(6(2^{D+1}-1)\) tests of degree at most \(2H+8\).

Indeed, in a tree of height at most \(D+1\), cut both descending edges
at every vertex with two internal children. Such a vertex must use
\((V,V)\). The remaining internal paths start at a two-leaf vertex
or at a cut vertex, whose provisional output is \(P_\epsilon\).
These initial state sets are exactly those of \(Y,Z\), since \(Y\)
admits \(V\) by the last transition of a codeword. Each path continues
with at most \(D\) parents having a leaf on the other side. At the root
it suffices to admit some state, and at any cut it must admit \(V\).
An internal sibling truncated to \(Y\) tests this latter requirement.
If all paths pass, the labelings join at the cuts. Otherwise truncating
at the two ends of a failing path gives a forbidden form. The lemma
extends the test to all heights.
\end{remark}

\subsection{The laws and a model giving the lower bound}

Include the forbidden patterns. Translate every law by replacing each
product by its \(C_i\), giving all vertices fresh pads and using the
same set of \(H(d-1)\) pad variables on both sides of a degree \(d\)
equality. Also impose invariance under transpositions of pads in a
single block and between a block and an immediate child block in
either data slot. These are finitely many multilinear equalities.
In any connected tree of complete blocks, these transpositions
generate the full symmetric group on its pads.

Given an \(\RR\)-algebra \(V\) of dimension \(n\) with products \(\mu_i\),
take \(V\oplus Kt\) and, for each proper prefix \(p\), a space with one
copy of \(V\) for each codeword extending \(p\). Multiply two elements
of \(V\) into the empty-prefix tuple \((\mu_i(x,y))_i\). Multiplication
of a prefix tuple by \(t\) on the prescribed side retains just the
coordinates extending the new prefix, returning the corresponding
vector in \(V\) on completion. All unspecified entries vanish.
This table has dimension at most \(cn+1\) and respects the transitions.
By Lemma~\ref{lem:sync} a block on arbitrary inputs evaluates to
\(\mu_i\) on the \(V\)-projections times the product of the \(t\)
coefficients of its pads. This verifies all translated laws and swaps.

For a cyclic pair with generator \(v\), use the subalgebra generated by
\(v+t\). Every original word of at least two leaves can be evaluated by
its translation with all inputs \(v+t\). Conversely, expand a word on
\(v+t\) and project to \(V\). A nonzero internal contribution to \(V\)
must finish a full block, since no original input has a prefix component.
Reading recursively, it comes from an original word of \(a\) leaves at
cost \((H+1)a-H\). The projection of the generated subalgebra therefore
fills \(V\), and its length is at least \((H+1)L(V,Kv)-H\).
Taking \(n\le\lfloor B/c\rfloor\) and adjoining \(k-1\) annihilating
generators proves the lower bound.

\subsection{Controlling arbitrary models}

Let \(G\) be a graded model of \(\CC\) of excess at most \(B\) as in
Lemma~\ref{lem:graded}. Put \(U=\bigoplus_{a\le H+1}G_a\).
Let \(d\) be the largest number of data leaves in a nonzero expression
made of complete blocks with inputs from \(U\) and pads from \(G_1\).
A single input is allowed. Positive grading makes \(d\) finite.

A longest nonzero word is legal. A subtree of state \(V\) is a leaf,
a complete block on two \(V\)-subtrees, or a chain ending at an initial
leaf of prefix state when read downwards. The last case has at most
\(H+1\) leaves. Thus each \(V\)-subtree is a block expression on at most
\(d\) short inputs, of total length at most \((2H+1)d-H\). A prefix root
adds at most \(H-1\) pads to a pair of such subtrees or starts at a
leaf. Hence the original length is at most \(Cd\).

We show \(d\le M_\RR(B)\). Fix a nonzero expression attaining \(d\)
and order its \(H(d-1)\) pads in a list \(z\). Write \(E_j\) for the
span of all block evaluations with at least \(j\) data leaves from
\(U\), allowing arbitrary pads from \(G_1\). Then \(E_{d+1}=0\) and
\(E_2\subseteq\bigoplus_{a\ge2}G_a\). Let \(Q\) be the free algebra on
a basis of \(U\) for the \(m\) original products, graded by data degree.
For \(1\le j\le d\) define
\[
 \theta_j:Q_j\longrightarrow E_j/E_{j+1}
\]
by evaluating with the first \(H(j-1)\) members of \(z\). The order
of assignment is immaterial by the swaps. Put \(J_j=\ker\theta_j\)
and \(J_j=Q_j\) for \(j>d\).

For any fixed \(H\)-tuple of degree-one pads, a block \(C_i\) sends
\(E_j\times E_b\) into \(E_{j+b}\): adjoining the block concatenates
the two sets of data leaves. By convention \(E_a=0\) for \(a>d\).
This filtration proves that \(J=\bigoplus J_j\) is an ideal. In multiplying a relation of
degree \(j\) by a word of degree \(b\), if \(j+b\le d\), allocate the
first \(H(j-1)\) pads to the relation, even when it is the right factor.
The other factor and the outer block use the remaining pads in the
prescribed list for degree \(j+b\). Replacing the evaluated relation
by a sum from \(E_{j+1}\) puts the result in \(E_{j+b+1}\). This works
on both sides for every operation. Likewise, in a law with words
substituted for its variables, allocate the same sublist to each
substituted word on both sides and use the remaining pads for the law.
The translation gives zero difference. Multilinearity now proves the
laws in \(Q/J\).

The degree \(d\) component is nonzero by the chosen evaluation, expanded
on the basis of \(U\). The quotient is generated in degree one.
No surjectivity of \(\theta_j\) is needed: its excess is
\[
 \sum_{j=2}^d \dim(Q_j/J_j)=\sum_{j=2}^d\rank\theta_j
 \le \sum_{j=2}^d\dim(E_j/E_{j+1})=\dim E_2\le B.
\]
Its length is \(d\). This proves Proposition~\ref{prop:code} without
any division by factorials or a common-value specialization of the pads.

\begin{proof}[Completion of the proof of Theorem~\ref{th:promise}]
Apply \eqref{eq:code} to Proposition~\ref{prop:switch} with \(B=N-k\).
For unrestricted generators use \(k=1\) below and excess \(N-1\) above.
Linear and exponential orders are preserved. The two cases thus decide
blank-tape halting if the promised algorithm exists.
\end{proof}

\section{A quantitative reduction from walks}\label{sec:walk}

For a synchronous relation on a nonempty finite alphabet \(\Sigma\),
let \(G_h\) be its directed graph on all words of width \(h\ge2\).
Let \(P(h)\) be the supremum of the numbers of edges of walks starting
anywhere, with value \(\infty\) if there is a cycle. Define
\[
 E(B)=\max_{h\ge2}\min\{P(h),B/(h+1)^2\}.
\]
The maximum exists since the second term tends to zero. The two
terms measure the walk available and the walk affordable, respectively.

\begin{theorem}[Walk estimate]\label{th:walk}
From the automaton one can compute a list \(\RR\) of laws of degree at
most four such that over every field and for integers \(B\ge0,\ k\ge1\)
\begin{equation}\label{eq:walk}
 2^{E(B)}\le\Lambda_\RR(B+k,k)\le M_\RR(B)
             \le64(B+1)2^{E(B)}.
\end{equation}
\end{theorem}

We first describe why the square appears. A string between branches
has \(h\) letters. At a cut, \(a\) letters of the next string may be
accounted for, while \(z\) steps recording comparisons are still
pending. For each \(0\le a\le h\) there are \(2a+1\) choices of \(z\).
The realizing algebra uses exactly these states. The main issue is to
force the same number of independent vectors in every other model.

\subsection{Comparing strings on opposite sides of a branch}

Use letters in \(\Gamma=\Sigma\times\{0,1\}\). A constant bit zero
means that the underlying string is read as written, and a constant
bit one means that it is read in reverse. Construct a complete
deterministic automaton on paired letters accepting
\((u,\rev v)\) exactly when \(u,v\) have constant opposite bits and
the word represented by \(v\) has an edge to that represented by \(u\).
The underlying pair arrives either in forward order on both tracks or
in reverse order on both, up to exchange. Thus regularity follows by
reversal and union. Write \(q_0,\delta,F\) for initial state, transition
and accepting set. Every walk has a lift to such strings by alternating
the bits.

Data types are flags \((u,v)\) with \(u\in\{0,I,E\}\) and
\(v\in\{0,+,*\}\). The first indicates zero, intermediate or complete
letter count. The second indicates zero, positive even or odd pending
count. Use separate products for each choice of the following indices,
with the other flag unchanged in each step.
\begin{itemize}
\item A letter step \(A_x\), \(x\in\Gamma\), changes the first flag
by \(0\to I,\ I\to I\) or \(I\to E\).
\item A step \(H\) changes the second flag by \(+\to *\).
A step \(J_\rho\) changes \(*\to0\) for a first record and \(*\to+\)
otherwise. The record \(\rho\) is specified below.
\end{itemize}
A branch \(M\) has the following choices of control. An active control
specifies a selected side and a state. A finished control requires
an accepting state. The idle branch, also called raw, selects no side.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Control & Selected input & Other input & Output\\
\midrule
Idle & \((E,0)\) & \((E,0)\) & \((0,0)\)\\
Active, unfinished & \((I,0)\) & \((E,0)\) & \((I,+)\)\\
Active, finished & \((0,0)\) & \((E,0)\) & \((E,+)\)\\
\bottomrule
\end{tabular}
\end{center}

Impose all type mismatches. Commute an \(A\) past an \(H\) or a \(J\),
transporting each step's auxiliary variable with it and adjusting the
unchanged flags. This is possible since the changes affect different
flags. Do not commute two letter steps or two recording steps.

At an idle branch choose either side. At an unfinished branch use the
selected side. For matched fragments with a letter above and a letter
below on that side, the comparison for the left choice is
\begin{equation}\label{eq:record}
 A_x\big(M(A_y(X,t),Y),u\big)=J_\rho\big(H(M'(X,Y),t),u\big).
\end{equation}
For the right choice the inner product on the left becomes
\(M(X,A_y(Y,t))\). The following conditions specify when to use this
identity and when to set its left side to zero.

Read \((x,y)\) from \(q_0\) if idle, otherwise from the stored state.
The upper letter starts at flag \(0\) if idle and \(I\) otherwise.
The lower letter ends at \(E\) if idle and \(I\) otherwise. The two
end tests ask whether the upper letter ends at \(E\) and whether the
lower letter starts at \(0\). If they disagree, or if both are true
and the new state is nonaccepting, set the left side to zero.
Otherwise \(M'\) stores the selected side and new state, finished
exactly when both tests are true. Record the old state (a special
idle marker on the first move), the two letters, new state and end
bit in \(\rho\). There is no side in the record. Use just the records
so obtained. Both recording steps keep the first flag output by \(M'\).
The step \(J_\rho\) takes \(*\) to \(0\) precisely for an idle marker,
and to \(+\) otherwise. A single \(H\) serves all records with the
same flags.

Finally, set every matched \(J_\rho(H(M'(X,Y),t),u)\) to zero unless
it is a permitted right side of \eqref{eq:record}. On a permitted
right side the control supplies the side, and the record recovers
the old control and both letter changes. Thus inversion is possible
on every nonzero fragment of this form. This finishes the finite list.

\begin{lemma}[Normalization]\label{lem:raw}
In a nonzero word all branches except possibly the highest can be made
raw, preserving their ancestry. Between consecutive raw branches the
gap is a complete letter string of length at least two. Two consecutive
gaps bounded by three raw branches have the same width and represent
an edge going upwards.
\end{lemma}
\begin{proof}
Every branch requests second flag zero on both inputs. If a branch
below another one is active, its second flag starts at \(+\), so the
first steps in its upward gap changing this flag must be \(H,J_\rho\).
Commute them down through the letters and invert \eqref{eq:record}.
The inversion inserts a letter above the branch and another below it
on the selected side, removing two recording steps. Iteration terminates
and leaves no active branch with a branch ancestor. From a raw output
no recording step can start. A raw-to-raw gap must therefore go from
\(0\) to \(E\) in its first flag using letters alone.

At the common branch compare the upper and lower strings from the
branch outwards. After each comparison commute the records above the
unprocessed upper letters. The end tests force equal lengths and
acceptance. Each adjacent pair of gaps can be checked on a fresh copy
of the normalized word. No simultaneous rewriting of overlapping
comparisons is required.
\end{proof}

\subsection{Realizing an arbitrary walk}

Let \(w_0,\ldots,w_n\) lift a walk of width \(h\), with strings written
from bottom to top. Write \(\rho_{i,p}\) for record \(p\) when comparing
\((w_i,\rev w_{i-1})\). Put
\[
 U_0=1,\qquad V_i=U_i+h,\qquad U_{i+1}=2V_i.
\]
Use an auxiliary vector \(\tau\) of degree one and data vectors
\[
 e(i;a,z),\qquad 0\le i\le n,\quad 0\le a\le h,\quad
 0\le z\le2a,\qquad z=0\ \text{if }i=0.
\]
Assign degree \(U_i+a-z\) and the flags given by \(a,z\).
These degrees are positive since \(U_i\ge2(1+h)\) for \(i>0\).
All entries require matching types. A step uses \(\tau\) on the right.
The only nonzero products are the following.
\begin{enumerate}
\item A letter increases \(a\) by one, reading \(w_i\) at that new
position. The step \(H\) decreases positive even \(z\) by one. At
\(z=2p-1\) the step \(J_{\rho_{i,p}}\) decreases \(z\) by one.
\item A branch into level \(i\ge1\) uses two level \(i-1\) vectors with
\(z=0\). In the idle case take \(p=0\) and both counts \(h\).
For an active branch use count \(h-p\) on the selected side and \(h\)
on the other, \(1\le p\le h\). Require the state after \(p\) pairs and
the finished flag exactly at \(p=h\). Return \(e(i;p,2p)\).
\end{enumerate}

\begin{lemma}\label{lem:model}
The table satisfies the list. The subalgebra generated by
\(g=\tau+e(0;0,0)\) has length \(V_n=(2h+1)2^n-h\) and dimension
at most \(1+(h+1)+n(h+1)^2\).
\end{lemma}
\begin{proof}
All entries add degrees. Commutations hold also for zero entries:
increasing \(a\) and decreasing \(z\) preserve \(z\le2a\), and each
test reads only its own count. On a nonzero left side of
\eqref{eq:record} after \(p\) comparisons the upper letter reads
position \(p+1\) of \(w_i\) and the lower one position \(h-p\) of
\(w_{i-1}\). The tests agree. On the right the selected input count
is one lower and the new branch outputs \(e(i;p+1,2p+2)\).
The two recording steps reduce the pending count to \(2p\), giving
the same result. Conversely, consider any nonzero fragment
\(J_\rho(H(M'(X,Y),t),u)\) on basis inputs. Both \(t\) and \(u\)
must equal \(\tau\), and \(M'\) must return \(e(i;s,2s)\) with
\(s\ge1\). Thus \(J_\rho\) forces \(\rho=\rho_{i,s}\). The lower letter
recovered from this record increases the selected input count from
\(h-s\) to \(h-(s-1)\). The recovered branch outputs
\(e(i;s-1,2s-2)\), also when \(s=1\) and the branch is idle. The
upper letter then gives \(e(i;s,2s-2)\), the value of the fragment.
This proves the reverse implication and excludes every forbidden
right side.

The first letter on \((g,g)\) uses just the data and auxiliary
summands required. Complete \(w_0\), then apply the idle branch to two
copies and write the next string, using \(g\) on the right of each
step. This reaches degree \(V_n\), the highest in the table. Positive
grading proves the length claim. The count at each positive level is
\(\sum_{a=0}^h(2a+1)=(h+1)^2\).
\end{proof}
\subsection{A dimension lower bound in every model}

\begin{lemma}[Testing a cut]\label{lem:rank}
In a normalized nonzero word on degree-one inputs of a graded model,
let \(B_0,B_1,B_2,B_3\) be four successive raw branches in descending
order on one path. Write \(h\) for the common gap width and \(b\) for
the size in leaves at \(B_1\). Degrees in \([b-h,b+h]\) above one
contain at least \((h+1)^2\) independent vectors.
\end{lemma}
\begin{proof}
For \(0\le a\le h,\ 0\le z\le2a\), put \(p=\lceil z/2\rceil\) and
\(\epsilon=2p-z\). Make \(p\) comparisons at \(B_1\) towards \(B_2\).
The records from the branch upwards occur in reverse comparison
order, each as \(H\) then \(J\). Use commutations to arrange the
steps above the new branch in two portions:
\begin{enumerate}
\item the next \(a-p\) remaining upper letters, then the first \(H\)
if \(\epsilon=1\);
\item the remaining \(z\) recording steps, then the last \(h-a\)
upper letters.
\end{enumerate}
Cut after the first portion. The inner value is a vector \(r_{a,z}\).
The outer part of the whole word defines a linear map \(T_{a,z}\)
on such vectors. Its own vector gives the original nonzero result.
The vector has degree
\[
 b-p+(a-p)+\epsilon=b+a-z.
\]
Even the smallest cut retains the branch and the subtree at \(B_2\).

Suppose \(T_{a,z}(r_{a',z'})\ne0\). The second flag at the join forces
\(\epsilon'=\epsilon\), since precisely odd pending counts have flag
\(*\). This includes the case when the next operation is \(B_0\)
itself. In the gap from the modified \(B_1\) to \(B_0\) there are
\(z+\epsilon'=2p\) recording steps. Invert locally as in
Lemma~\ref{lem:raw}. All these steps must be used: after reaching idle
none could remain, and an active branch could not meet the zero second
flag at \(B_0\) with no steps left. Each inversion uses the side
towards \(B_2\), which persists until idle. The restored gap below
\(B_1\) has width \(h-p'+p\). The gap between \(B_2\) and \(B_3\)
was untouched. Comparison at \(B_2\) therefore gives \(p'=p\), hence
\(z'=z\). The restored upper gap now has width
\[
 (h-a)+(a'-p')+p=h+a'-a.
\]
Comparison at \(B_1\) gives \(a'=a\). Thus the tests kill all
off-diagonal entries, proving independence even within a common degree.
No condition on branches above \(B_0\) was used.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:walk}]
For \(E(B)\ge2\) take a maximizing width and \(n=\lfloor E(B)\rfloor-1\).
Then \(n\ge1\) and \((n+1)(h+1)^2\le B\). Lemma~\ref{lem:model}
fits in dimension \(B+1\), with \(V_n\ge4\cdot 2^n\ge2^{E(B)}\).
For \(E(B)<2\) keep only a letter \(I\to I\) with second flag zero,
using the chain \(e_{j-1},\tau\mapsto e_j\) of
Proposition~\ref{prop:switch}. All laws hold, giving length \(B+1\).
This suffices since \(E(B)\le B/9\) for \(B\le2\) and \(2^{E(B)}<4\)
otherwise. Adjoin \(k-1\) annihilating generators.

For the upper bound normalize a word of top degree \(L\) in the
associated grading. Follow the larger child at a branch and the data
child at a step. Ignore initial steps and the highest branch. Denote
the sizes at the remaining raw branches by \(b_1,\ldots,b_r\).
By the path bound of Lemma~\ref{lem:graded}, whenever defined,
\[
 b_1\ge L/2-2B,\qquad b_{i+1}\ge b_i/2-B,\qquad b_r\le2(B+1).
\]
Indeed a gap loses at most \(B\) leaves, and the larger input of the
last branch has only steps. If \(r\le1\) then \(L\le 8B+4\) by the
same bounds, including a path with no branch. Otherwise the raw gaps
have common width \(h\le B\).

Select \(b_1\), then after selecting \(b\) take the first subsequent
size strictly below \(b-2h\), until impossible. A next selection is at
least \(b/2-h-B\), and the last is at most \(2(B+1)+2h\).
Adding \(4(B+1)\) to each selected size, each next value is at least
half its predecessor. The first shifted value is at least \(L/2\)
and the last at most \(8(B+1)\). With \(t\) selections this gives
\(L\le8(B+1)2^t\).

Discard selections lacking a raw predecessor or two raw successors
in the chain, losing at most three. For the \(m\) remaining selections
the intervals in Lemma~\ref{lem:rank} are disjoint. Hence
\(m(h+1)^2\le B\). The chain has \(r-1\) gaps and \(r-2\) comparisons
forming a walk if \(r\ge3\), so \(m\le P(h)\). For \(r=2\) this
last bound holds because \(m=0\). Since \(m\le\min\{P(h),B/(h+1)^2\}\)
and \(t\le m+3\), we obtain
\(L\le 8(B+1)2^{E(B)+3}\), as required.
\end{proof}

\begin{corollary}\label{cor:estimate}
For the list in Theorem~\ref{th:walk} and for its one-product encoding,
both choices of profile satisfy, for some constant \(\eta>0\),
\begin{equation}\label{eq:estimate}
 \eta E(N)\le Y(N)\le E(N)+O(\log N)
 \qquad\text{for all sufficiently large }N.
\end{equation}
Polynomial boundedness is equivalent to absence of cycles at all
widths \(h\ge2\) together with \(P(h)=O(\log(h+1))\).
If \(P(h)=\Theta(h^\beta)\) for \(\beta>0\) and no width has a cycle,
then \(Y(N)=\Theta(N^{\beta/(\beta+2)})\).
\end{corollary}
\begin{proof}
The lower bound in \eqref{eq:code} permits the original excess
\(\lfloor(N-k)/c\rfloor-1\), at least a fixed positive fraction of \(N\)
eventually. Use monotonicity and \(E(aN)\ge aE(N)\) for \(0<a\le1\),
extending the defining formula to real budgets. The upper bound uses
excess at most \(N-1\). For unrestricted profiles use one generator
for the lower bound.

A cycle gives a linear lower bound for \(E\). In the acyclic case
take \(N=P(h)(h+1)^2\) at any width with \(P(h)>0\). Polynomial
boundedness forces
\(P(h)=O(\log(P(h)+1)+\log(h+1))\), hence \(P(h)=O(\log(h+1))\)
by absorbing the first logarithm into the left side for large \(P(h)\).
Conversely, for \(h\le\sqrt N\) the assumed logarithmic bound gives
\(P(h)=O(\log N)\), while larger widths have budget cap below one.

For power growth put \(x=N^{1/(\beta+2)}\). Below \(x\), use
\(P(h)=O(x^\beta)\), absorbing finitely many small widths since
they are acyclic. Above \(x\) the cap is at most \(N/x^2=x^\beta\).
At \(h=\lfloor x\rfloor\) both terms are of order \(x^\beta\).
These estimates require no monotonicity in the width.
\end{proof}

\begin{example}[A moving mark]\label{ex:mark}
On binary words, move a unique mark \(1\) one place to the right
until it reaches the last cell. Give all other words no outgoing edge.
The relation is synchronous and \(P(h)=h-1\). Thus
\(Y(N)=\Theta(N^{1/3})\), also for a single product and a single
generator. The balancing width is of order \(N^{1/3}\): a walk of
order \(h\) needs order \(h^3\) dimensions. Allowing the last mark
to return to the first cell creates a cycle already at width two.
Then \(E(N)=N/9\) and the original list has
\(\log\lambda(N)=N/9+O(\log N)\). The encoding into one product
preserves exponential order without asserting the same coefficient.
\end{example}

\section{Graphs with prescribed walk lengths}\label{sec:clock}

To apply the estimate we need to bound walks from arbitrary words,
including spurious machine configurations. The constructions use tracks
of equal width \(h\). Binary registers have \(h\) bits, least significant
bit first. Increment, comparison, bounded shifts and the power-of-two
test are synchronous by finite carry, finite delay or counting up to
two set bits. The residue of a register modulo a fixed integer is also
regular. A machine step on a fixed number of bounded tapes is
synchronous by the local tests of Section~\ref{sec:switch}. A finite
combination of such tests, with intermediate tracks projected out,
is effective. All overflows block a transition, unless a different
rule is specified. Structurally malformed words have no successor.
A correctly shaped but falsely initialized word needs a separate bound.

\subsection{Logarithmic rounds}

Fix a computable predicate \(D(e,u,v)\) and the question
\(\exists u\,\forall v\,D(e,u,v)\) over nonnegative integers. Starting
at \(u=0\), test \(v=0,1,\ldots\) until a failure occurs, emit one
pulse, increment \(u\), and start the tests again. Take individual
machine steps as ticks, allowing at most one pulse per tick. Let
\(w_t\) be one plus the number of pulses in the first \(t\) ticks.
It is nondecreasing, \(1\le w_t\le t+1\), and bounded exactly on
positive instances. No bound on the running time of an individual
test is needed. In a many-one reduction, the total predicate \(D\)
is fixed once and the instance \(e\) is compiled into the finite
program. No threshold for the widths that suffice to run the program
has to be computed.

\begin{lemma}[Thinning]\label{lem:thin}
Write \(m=\lfloor\log h\rfloor\). Suppose a fixed deterministic
synchronous update can be initialized by a synchronous reset. For
all sufficiently large \(h\), assume that starting in that configuration
it fits within width \(h\) and outputs an integer \(M(h)\ge1\) after
\(m\) ticks. There is an acyclic synchronous graph with
\begin{equation}\label{eq:round}
 P(h)=(m+1)(M(h)+1)-1
\end{equation}
at all such widths.
\end{lemma}
\begin{proof}
A separate track holds a nonempty subset of marked positions. With at
least two marks, retain exactly the second, fourth and subsequent
even-numbered marks in one scan and execute one tick. All marks initially
present give exactly \(m\) ticks. Any initial subset gives at most \(m\).
With one mark allow a reset edge exactly when a completed output is
present and the separate round index \(r\) is smaller than this output.
For the tick computations below the current registers supply the output.
Increment \(r\) and initialize all other tracks, including all marks.
On every other edge hold \(r\) fixed. The computation has no access
to \(r\). Strict thinning between resets and the increasing bounded
index exclude cycles at every width, even when overflow can occur.

Let \(T=m+1\) and \(M=M(h)\). The clean start at \(r=0\) gives
\(M\) rounds of \(T\) edges, each ending with a reset, followed by
\(T-1\) ticks. The failed test adds no edge. From an arbitrary start,
a walk with no reset has at most \(T-1\) edges. If there is a first
reset it occurs within \(T\) edges, restores a clean computation and
leaves \(r\ge1\). Thus at most \(M-1\) more full rounds and \(T-1\)
final ticks are possible. The total is at most
\(T+(M-1)T+T-1\), proving equality in \eqref{eq:round}.
\end{proof}

\begin{proof}[Polynomial boundedness in Theorem~\ref{th:index}, hardness]
Run the search for one step per tick and take \(M(h)=w_m\). Since the
machine starts blank with its program in finite control, \(m\) steps
fit for large \(h\). The bound \(P(h)=O((1+\log h)^2)\) implies
\(E(N)=O((1+\log N)^2)\) by splitting at \(\sqrt N\).
Hence \(X(N)\to0\) for all outputs. By \eqref{eq:round} and
Corollary~\ref{cor:estimate} the profile is polynomially bounded exactly
when \(w_t\) is bounded. In the negative case, taking
\(h=\lfloor N^{1/3}\rfloor\) even gives \(Y(N)/\log N\to\infty\).
\end{proof}

\subsection{Separating a limit from a sharp order}

Fix rational \(0<\alpha<1\), and put
\(\beta=2\alpha/(1-\alpha)=p/q\), with positive integers \(p,q\).
The factor \(m+1\) for one round must be compensated to distinguish a
bounded factor from an unbounded one. Define
\[
 d_t=\lfloor\beta t\rfloor-\lfloor\log(t+1)\rfloor+
                   \lfloor\log w_t\rfloor .
\]
Keep registers for \(t,w_t\) and a power of two \(A_t\), initially
\(0,1,1\), respectively. At each tick shift \(A_t\) by
\(d_{t+1}-d_t\) bits, clipping its value below at one. These shifts
are bounded in size. Their amounts use \(t\bmod q\), a power-of-two
test on \(t+2\), and a power-of-two test on the new pulse count
\(w_{t+1}\) when it increases. Thus each tick is synchronous.
Induction gives
\[
 \log A_t=d_t-\min_{0\le s\le t}d_s .
\]
Since \(\lfloor\beta s\rfloor-\lfloor\log(s+1)\rfloor\) is bounded
below and \(d_0=0\), the correction is bounded. The registers need
only \(O(m+1)\) bits during a clean round. Exponentiating and
using \(2^m\le h<2^{m+1}\) gives
\[
 A_m=\Theta\!\left(\frac{2^{\beta m} w_m}{m+1}\right)
     =\Theta\!\left(\frac{h^\beta w_m}{m+1}\right).
\]
Use \(M(h)=A_m\) in Lemma~\ref{lem:thin}. Since \(A_m\ge1\),
we have \(P(h)=\Theta((m+1)A_m)\), so
\begin{equation}\label{eq:sharp}
 P(h)=\Theta(h^\beta w_{\lfloor\log h\rfloor}).
\end{equation}

\begin{proof}[Both sharp-order hardness claims in Theorem~\ref{th:index}]
For every \(\varepsilon>0\), the walk length is eventually bounded below
by a positive multiple of \(h^\beta\) and above by a constant times
\(h^{\beta+\varepsilon}\). The splits in
Corollary~\ref{cor:estimate} give
\[
 \alpha\le\liminf X(N)\le\limsup X(N)
        \le(\beta+\varepsilon)/(\beta+\varepsilon+2).
\]
Thus \(X\to\alpha\) independently of the answer. Bounded \(w_t\)
gives the sharp order by \eqref{eq:sharp}. Otherwise, at
\(N_h=P(h)(h+1)^2\), for a constant \(c_0>0\) and all large \(h\),
\[
 \frac{Y(N_h)}{N_h^\alpha}\ \ge\
  \eta\,\frac{P(h)^{1-\alpha}}{(h+1)^{2\alpha}}
  \ \ge\ c_0\,w_{\lfloor\log h\rfloor}^{\,1-\alpha}\longrightarrow\infty .
\]
No other exponent can work since the limit already determines it.
\end{proof}

\subsection{Sparse changes of exponent}

For a \(\Pi^0_3\) question \(\forall j\,\exists u\,\forall v\,D(e,j,u,v)\)
run one candidate search for each row \(j\ge0\) by fair dovetailing.
Use one deterministic machine which emits the label \(j\) once for
each refutation in row \(j\). It writes the label before signaling a
pulse, with at most one pulse in any individual machine step \(i\ge1\).
A row emits infinitely often exactly when it has no successful candidate.

We use a longer round to read the width. In phase one a timer traverses
the \(h\) cells, incrementing a binary counter at each edge, including
the last. On that last edge initialize a fresh computation with the
resulting width and a fresh timer. Phase two allows \(h-1\) computation
steps, idling on completion, and uses the last edge to test for completed
output \(M\) and \(r<M\). On success increment \(r\) and reset all other
tracks to the start of phase one. On failure stop without an edge. The timers are single
marks and all assignments are synchronous. Keep \(r\) separate from
the computation and unchanged except on a successful reset. The two
timers advance strictly between resets, so every width is acyclic.
From any initial configuration the first reset takes at most \(2h\)
edges if it occurs at all. It leaves \(r\ge1\) and restores both the
correct width computation and the prescribed initial data. Therefore
the count in Lemma~\ref{lem:thin}, now with \(T=2h\), gives
\begin{equation}\label{eq:long}
 P(h)=2h(M(h)+1)-1
\end{equation}
whenever a clean computation fits and returns \(M(h)\ge1\).

Take \(m=\lfloor\log h\rfloor\). Output \(M(h)=1\) except when
\(m=4^i\) for some \(i\ge1\) and machine step \(i\) emits \(j\).
In that case output
\[
 M(h)=2^{\lfloor m\,2^{-j}\rfloor}.
\]
This takes polynomial time in \(m+1\), hence fits for all large \(h\).
Indeed the binary width is read up to its highest set bit, which can
be marked on the phase change by a regular test. Simulate only \(i\)
steps on a special width, and set the exponent to zero directly when
\(j>\lfloor\log m\rfloor\). The output uses at most \(m+1\) bits.

\begin{proof}[Convergence hardness in Theorem~\ref{th:index}]
If every row succeeds, each fixed finite set of labels eventually
disappears. Then \(P(h)=h^{1+o(1)}\) by \eqref{eq:long}, and the
same power bounds as in Corollary~\ref{cor:estimate}, applied to
\(h\) below and \(h^{1+\varepsilon}\) above for every \(\varepsilon>0\),
give \(X\to1/3\).
If a label \(j\) recurs infinitely often, take \(h=2^{4^i}\) at its
pulses. Along these widths \(P(h)=\Theta(h^{1+2^{-j}})\).
At \(N_h=P(h)(h+1)^2\), \eqref{eq:estimate} gives
\[
 \limsup X(N)\ge\frac{1+2^{-j}}{3+2^{-j}}>1/3.
\]

For all machines the lower bound \(P(h)\ge 2h\) eventually gives
\(\liminf X\ge1/3\). To show equality put \(a=4^i,\ H=2^{3a}\) and
\(N=H^3\). Widths below \(2^{a+1}\) have \(P(h)=O(2^{2a})=o(H)\),
since \(M(h)\le h\) and the finitely many exceptional widths are
acyclic. From \(2^{a+1}\) through \(H\) there is no special width,
so \(P(h)=O(H)\). For larger widths the budget cap is at most \(H\).
Hence \(Y(H^3)=O(H)\) and \(\liminf X=1/3\). This proves divergence
exactly when some row fails and finishes the hardness proofs.
\end{proof}

\section{Computing finite values and recognizing asymptotic properties}\label{sec:index}

\begin{lemma}\label{lem:finite}
Over each fixed finite or algebraically closed field,
\(\Lambda_\RR(N,k)\) and \(\Lambda_\RR(N)\) are computable uniformly
in the input list and the admissible integer parameters.
\end{lemma}
\begin{proof}
For \(k\le n\le N\) fix the first \(k\) basis vectors as generators
by change of basis. Use variables for the structure constants.
Evaluation of each law on all basis tuples gives polynomial equations,
sufficient by multilinearity. For each \(l\) let \(D_l\) be the matrix
of values of all words of at most \(l\) leaves on those generators,
with \(D_0\) empty. The conditions for exact length \(l\) are
\[
 \rank D_{l-1}<n,\qquad \rank D_l=n .
\]
They are finite Boolean combinations of polynomial equations by minors.
By Lemma~\ref{lem:graded} it suffices to test \(1\le l\le2^{n-k}\).
Over a finite field enumerate the tables. Over an algebraically closed
field use decidability in the fixed characteristic \cite{Marker}.
Equivalently, split disjunctions, replace \(f\ne0\) by \(yf=1\) with a
fresh variable, and test for the unit ideal over the prime field by
Gr\"obner bases and the Nullstellensatz. The polynomials have integer
coefficients, so a presentation of arbitrary elements of \(K\) is
unnecessary. Taking the finite maxima finishes the computation.
\end{proof}

\begin{proof}[Upper bounds and completion of Theorem~\ref{th:index}]
Work throughout on the domain of \eqref{eq:xy}. Polynomial
boundedness is equivalent to \(\exists C\in\NN\,\forall N\,
\lambda(N)\le N^C\), since a larger exponent absorbs any fixed factor
and finite exceptions. This is a \(\Sigma^0_2\) test.

For sharp growth use the uniformly computable reals
\(s_N=\log N\) and \(t_N=\log Y(N)\). For an integer \(C\ge0\)
form the closed intervals
\[
 I_N(C)=\left[(t_N-C)/s_N,\ (t_N+C)/s_N\right].
\]
For a prescribed rational exponent use the singleton \(J=\{\alpha\}\).
For an unspecified real exponent allow \(J=[1/j,1-1/j]\) for any
integer \(j\ge2\). In either case the property is that for some
allowed integer parameters
\[
 J\cap\bigcap_N I_N(C)\ne\varnothing .
\]
Indeed the logarithmic error bound is exactly a two-sided constant
factor for \(Y\), with finite exceptions absorbed in \(C\). For fixed
parameters emptiness has a finite witness by compactness of \(J\).
For a finite subfamily together with \(J\), emptiness amounts to the
maximum lower endpoint being strictly greater than the minimum upper
endpoint. This strict inequality is semidecidable by rational
approximations, even when some other endpoints coincide. Dovetail these tests. Nonemptiness is therefore a
\(\Pi^0_1\) condition, giving the two \(\Sigma^0_2\) bounds without
quantifying over codes for real numbers.

Finally compute rationals \(x_N\) with \(|x_N-X(N)|\le1/N\).
Convergence is equivalent to
\[
 \forall r\ge1\ \exists n\ \forall i,j\ge n\quad
                     |x_i-x_j|\le 2^{-r},
\]
with \(n\) in the domain. This is a \(\Pi^0_3\) test. The reductions
in Section~\ref{sec:clock} prove matching hardness.
\end{proof}

\subsection*{Why a finite computation does not settle the growth law}

The finite procedure gives an additional consequence of
Theorem~\ref{th:promise}. Even on the promised lists over these fields,
there is no computable rule for choosing a finite stopping point from
the identities and the observed profile values that always returns
the correct alternative. Otherwise computing each requested value
would implement the forbidden decision algorithm. The upper bounds
here use a field decision procedure only at the finite stage. The
reductions themselves use no such procedure.

\clearpage
\pdfbookmark[1]{Funding and AI use declaration}{declarations}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\pdfbookmark[1]{References}{bibliography}
\renewcommand{\bibfont}{\small\raggedright}

\end{document}